\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Solutions to Bianchi's covariogram problem and Kobayashi's Fourier zero-set problem for C2+ convex bodies},
  pdfkeywords={Bianchi's covariogram problem, Kobayashi's Fourier zero-set problem, phase retrieval, convex bodies, Fourier-Laplace transform, antipodal curvature ratio, surface area measure, stationary phase},
  pdfauthor={Sihan Chen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{\mathbb S^{n-1}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sig}{\operatorname{sig}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\title[Bianchi's and Kobayashi's problems]{Solutions to Bianchi's
covariogram problem and Kobayashi's Fourier zero-set problem for
\(C^2_+\) convex bodies}
\author{Sihan Chen}
\address{Chongqing Bashu Science City Secondary School, Chongqing, China}
\date{}

\begin{document}
\begin{abstract}
In each dimension \(n\ge2\), the covariogram of a convex body with
absolutely continuous surface area measure determines it among all
convex bodies, up to translation and point reflection. This includes
all bodies of constant width and all \(C^2_+\) bodies. For a general
convex body it suffices that the absolutely continuous part of its
surface area measure fail to be even. The proof uses averaged
stationary phase and a half-plane Jensen inequality. If both
antipodal densities are positive on a set of positive spherical
measure, the complex zero set of the Fourier--Laplace transform
determines the body up to translation within that class without
multiplicity data. In dimension three, width and the ordered antipodal
curvature ratio also give uniqueness up to translation for
\(C^{1,1}\) support functions with uniformly positive radii.
\end{abstract}
\maketitle

\section{Introduction}

For a convex body \(X\subset\R^n\), \(n\ge 2\), define
\[
 g_X(x)=\vol_n(X\cap(X+x)),\qquad
 F_X(\zeta)=\int_X \ee^{\ii\zeta\cdot x}\dd x,\qquad \zeta\in\C^n.
\]
A convex body is a compact convex set with nonempty interior. The
dot product in the transform is complex bilinear. The convolution
identity \(g_X=\mathbf 1_X*\mathbf 1_{-X}\) gives, by Fubini on complex
frequencies, the identity below whenever \(g_K=g_L\).
\begin{equation}\label{eq:cov-product}
 F_K(\zeta)F_K(-\zeta)=F_L(\zeta)F_L(-\zeta)
 \qquad(\zeta\in\C^n).
\end{equation}
On real frequencies the product is \(|F_X|^2\). Both translations and
point reflections preserve \(g_X\).

Matheron's planar conjecture \cite{Matheron} was proved for \(C^2_+\)
bodies by Bianchi, Segala and Vol\v{c}i\v{c} \cite{BianchiSegalaVolcic}
and in full by Averkov and Bianchi \cite{AverkovBianchi}. Here \(C^2_+\)
means that the boundary is \(C^2\) and its Gauss curvature, the product
of its principal curvatures, is positive everywhere. Bianchi proved
uniqueness for three-dimensional convex polytopes and constructed
direct-product counterexamples in dimensions at least four
\cite{Bianchi2005,BianchiPolytopes}. He asked whether uniqueness holds
for three-dimensional \(C^2_+\) bodies \cite[Problem~5]{BianchiProblems}.
His Fourier--Laplace method gives a uniqueness theorem for pairs of
positively curved bodies with a dimension-dependent smoothness
assumption, which is \(C^9\) in dimension three
\cite[Theorem~1.1]{BianchiFourier}.
Averkov and Bianchi \cite[Theorem~4(i)]{AverkovBianchiRestricted}
proved generic uniqueness in the Baire category sense in each
dimension, using covariogram data near the boundary of the
difference body.

Let \(\sigma=\mathcal H^{n-1}|_{\Sph}\) be spherical area measure.
Write \(S_X\) for the pushforward of boundary area by the almost
everywhere defined outer unit normal. In the Lebesgue decomposition
\(S_X=s_X\,\sigma+(S_X)_{\mathrm{s}}\), choose a finite nonnegative
Borel representative of \(s_X\).
Set
\[
 \begin{aligned}
 T_X&=\{u\in\Sph:s_X(u)>0,\ s_X(-u)>0\},\\
 U_X&=\{u\in\Sph:s_X(u)\ne s_X(-u)\}.
 \end{aligned}
\]
The sets are independent of this choice up to spherical null sets.

\begin{theorem}\label{thm:covariogram}
Let \(K,L\subset\R^n\) be convex bodies with \(g_K=g_L\).
If \(\sigma(U_K)>0\), then \(L\) is a translate of \(K\) or of \(-K\).
\end{theorem}

\begin{corollary}\label{cor:positive}
If \(S_K\) is absolutely continuous, its covariogram determines \(K\)
among all convex bodies up to translation and point reflection.
In particular this holds when the support function of \(K-K\) is
\(C^{1,1}\), hence for every body of constant width. It also holds
for every \(C^2_+\) convex body.
\end{corollary}

Corollary \ref{cor:positive} answers Bianchi's three-dimensional
\(C^2_+\) question and allows an arbitrary convex competitor. The
case of arbitrary three-dimensional convex bodies is still open.
Theorem~\ref{thm:covariogram} and Corollary~\ref{cor:positive}
reduce that case to nonsymmetric bodies for which the asymmetry of
the surface area measure is entirely singular. This can occur even
with positive density: for a noncentrally symmetric polytope \(P\)
and the unit ball \(B^n\), the density of \(S_{P+rB^n}\) is
\(r^{n-1}\) almost everywhere. Indeed, off the boundaries of
the vertex normal cones of \(P\) the support of \(P\) is linear,
so the curvature-radius matrix of \(P+rB^n\) equals \(rI\).

The direct-product examples have singular surface area measure. For a
product \(X=X_1\times X_2\), the points with both coordinates in the
respective factor boundaries form a set of boundary area zero. At
almost every other boundary point the normal lies in a factor
subspace, and the two subspheres of factor normals are spherical
null sets. Under an invertible linear map \(B\), the normals change
by the sphere diffeomorphism \(u\mapsto B^{-\mathsf T}u/|B^{-\mathsf T}u|\).
Thus singularity persists under the linear images used in these examples.

Kobayashi asked whether the complex zero set of \(F_X\) determines \(X\)
up to translation \cite{Kobayashi1986,Kobayashi1989}. Bianchi states
the convex-body problem in \cite[Problem~3.24]{BianchiSurvey}.
Kobayashi proved injectivity in the smooth positively curved planar class
\cite[Corollaries~1.12 and~2.3.11]{Kobayashi1989}.

\begin{theorem}\label{thm:zero-set}
Let \(K,L\subset\R^n\) be convex bodies. Suppose \(T_K\) and \(T_L\)
each have positive spherical measure. If
\[
 \{\zeta\in\C^n:F_K(\zeta)=0\}=\{\zeta\in\C^n:F_L(\zeta)=0\}
\]
as sets, then \(L\) is a translate of \(K\).
\end{theorem}

Theorem \ref{thm:zero-set} applies in particular to any two \(C^2_+\)
bodies.
Kobayashi also asked about determination by width and the ordered
antipodal Gauss-curvature ratio \cite[Problem~1.13]{Kobayashi1989}.
Bianchi restated this question in \cite[Problem~3.27]{BianchiSurvey}.
Write \(h_X\) for the support function and \(w_X(u)=h_X(u)+h_X(-u)\)
for the width. The curvature-radius matrix is
\(A_X(u)=\nabla^2_{\Sph}h_X(u)+h_X(u)I\) almost everywhere for a
\(C^{1,1}\) support function. For a smooth positively curved
boundary, let \(\kappa_X(u)\) be the Gauss curvature at the point
with outer normal \(u\). Then
\(s_X(u)/s_X(-u)=\kappa_X(-u)/\kappa_X(u)\).

\begin{theorem}\label{thm:ratio}
Let \(K,L\subset\R^3\) be convex bodies whose support functions are
\(C^{1,1}\) and whose curvature-radius matrices are bounded below almost
everywhere by a positive multiple of the identity on the tangent plane. If
\[
 w_K=w_L,\qquad
 \frac{s_K(u)}{s_K(-u)}=\frac{s_L(u)}{s_L(-u)}
 \quad\text{for almost every }u\in\mathbb S^2,
\]
then \(K\) and \(L\) are translates. In particular, the ordered data
determine any \(C^2_+\) body in \(\R^3\) within that class.
\end{theorem}

The large radial zeros for smooth bodies were studied by Kobayashi
\cite[Theorem~2.3.6]{Kobayashi1989} and Bianchi
\cite[Theorems~4.1 and~4.2]{BianchiFourier}. In
Sections~\ref{sec:geometry} and~\ref{sec:stationary}, we identify the
endpoint coefficients from the density \(s_X\) and prove an averaged
formula in a complex strip. The estimate permits an angular exceptional
set of arbitrarily small measure, which accommodates concentration at
singular parts of the surface area measure. It gives simple radial zeros
whose angular count exhausts the leading term in Jensen's bound
(Section~\ref{sec:zeros}). Thus any part of the divisor that misses
these simple zeros has sublinear average radial count on the chosen
directions. When one endpoint contribution dominates the other,
Lemma~\ref{lem:dominant-endpoint} gives a sublinear count in a half-plane
by bounding the boundary logarithmic integral.
Section~\ref{sec:sparse} uses a Remez inequality on the Taylor
coefficients of the even product of a factor and its reflection. This
product has minimal exponential type, and the factor contributes a
linear functional to the growth along purely imaginary rays. Since
that growth recovers the support function of each body, the divisor
comparisons in Section~\ref{sec:determination} yield translation
rigidity. Section~\ref{sec:ratio} proves the width and ratio result
by a separate elliptic argument in dimension three.

\section{Support functions and section asymptotics}\label{sec:geometry}

Write \(H_X(x)=\max_{p\in X}p\cdot x\) for the homogeneous support
function and set
\[
 a_X(u)=-h_X(-u),\qquad b_X(u)=h_X(u),\qquad
 d=n-1,\qquad \beta=d/2 .
\]
Thus \(w_X=b_X-a_X\). An inscribed ball gives a positive lower bound
on \(w_X\), and the diameter of \(X\) gives an upper bound.
Alexandrov's theorem \cite[Section~6.4]{EvansGariepy} gives a second-order
expansion of \(H_X\) at Lebesgue-almost every point of a Euclidean annulus.
Since \(H_X\) is positively homogeneous of degree one, the existence
of this expansion is invariant along each positive ray. It therefore holds at
\(\sigma\)-almost every \(u\in\Sph\). At such a direction,
\(p_X(u)=D H_X(u)\) is the unique supporting point, and
\[
 A_X(u)=D^2 H_X(u)|_{u^\perp}
       =\nabla^2_{\Sph}h_X(u)+h_X(u)I
\]
is positive semidefinite. The last equality follows by expanding
\(H_X(u+v)=|u+v|h_X((u+v)/|u+v|)\) for \(v\in u^\perp\).
The surface area density satisfies
\begin{equation}\label{eq:area-density}
 s_X(u)=\det A_X(u)\quad\text{for almost every }u .
\end{equation}
For the normalization in \eqref{eq:area-density}, let \(F_1(H_X,\cdot)\)
denote the Hessian measure with index \(1\) in Colesanti and Hug's
local Steiner formula. In that formula the coefficient of
\(\rho^{n-1}\) is \(nF_1(H_X,\cdot)\). The homogeneity
\(\partial H_X(ru)=\partial H_X(u)\) for \(r>0\) implies
\(F_1(H_X,bG)=bF_1(H_X,G)\) for \(b>0\). Indeed, the parallel set
\(\{x+\rho p:x\in bG,\ p\in\partial H_X(x)\}\) is \(b\) times the
corresponding parallel set of \(G\) at scale \(\rho/b\).
Comparing the coefficients of \(\rho^{n-1}\) gives the scaling.
In particular, \(F_1(H_X,\cdot)\) gives zero mass to the origin.
For any Borel \(E\subset\Sph\),
\cite[Corollary~5.10]{ColesantiHugSupport} now gives
\[
 nF_1(H_X,\{ru:0<r\le 1,\ u\in E\})=S_X(E).
\]
Scaling and subtracting give, for \(0<a<b\),
\[
 F_1(H_X,\{ru:a<r\le b,\ u\in E\})=\frac{b-a}{n}S_X(E).
\]
The annular sectors determine the measure off the origin. In polar
coordinates the preceding identity gives \(n^{-1}(\mathrm dr)\otimes S_X\).
The singular angular part is carried
by a Lebesgue-null cone, and Euclidean volume is \(r^{n-1}\dd r\dd\sigma(u)\).
The Lebesgue density at \(ru\) is thus \(r^{1-n}s_X(u)/n\).
By \cite[Theorem~2]{ColesantiHug}, the same density is
\(\sigma_{n-1}(D^2H_X(ru))/n\), where \(\sigma_{n-1}\) is the elementary
symmetric function of degree \(n-1\). The identity
\(H_X((1+t)u+v)=(1+t)H_X(u+v/(1+t))\) for \(v\perp u\) and
\(|t|<1\) shows that the radial row and column of the Alexandrov
Hessian at \(u\) are zero. Scaling the expansion to \(ru\) gives
the tangent block \(r^{-1}A_X(u)\).
Equating the two expressions gives \eqref{eq:area-density}.

\begin{lemma}\label{lem:section}
At almost every \(u\), the section at depth \(s\) below the upper
supporting hyperplane has \(d\)-dimensional volume
\begin{equation}\label{eq:section-volume}
 \mathcal H^d\bigl(X\cap\{x:u\cdot x=b_X(u)-s\}\bigr)
  =\omega_d(2s)^\beta\sqrt{s_X(u)}+o(s^\beta)\qquad(s\downarrow0),
\end{equation}
where \(\omega_d\) is the volume of the unit ball in \(\R^d\).
At a direction with an Alexandrov expansion of \(H_X\), the matrix
\(A_X(u)\) is positive definite if and only if the boundary near the
supporting point is a graph over \(u^\perp\) and its depth has a
positive-definite quadratic expansion there. In that case the depth
Hessian is \(A_X(u)^{-1}\).
\end{lemma}

\begin{proof}
Translate the supporting point to \(0\), use \(u^\perp\) as the
horizontal plane, and let \(A=A_X(u)\). In these coordinates
\[
 \phi(v):=H_X(u+v)=\tfrac12 v^{\mathsf T}Av+o(|v|^2),
 \qquad v\in u^\perp .
\]
If \(y-su\in X\), then \(y\cdot v\le s+\phi(v)\). The vectors \(y\)
in these sections tend uniformly to \(0\) as \(s\downarrow0\), by
compactness and uniqueness of the supporting point. For fixed
\(\delta>0\) insert \(v=(A+\delta I)^{-1}y\) and use
\(\phi(v)\le \tfrac12 v^{\mathsf T}(A+\delta I)v\) near \(0\). The section
is contained in
\[
 y^{\mathsf T}(A+\delta I)^{-1}y\le 2s.
\]
If \(A\) is singular, the ellipsoid gives a bound for the limsup of
the section volume divided by \(s^\beta\). That bound tends to zero
as \(\delta\downarrow0\).

Suppose \(A>0\). A second unit normal at \(0\) would have a nonzero
tangential component, since opposite normals at the same point
force \(X\) into a hyperplane. Adding a small multiple of the
second normal to \(u\) and dividing by the \(u\)-component gives a
support normal \(u+v\) for arbitrarily small nonzero \(v\in u^\perp\).
This gives \(\phi(v)=0\) in contradiction to \(A>0\). Thus \(u\) is
the unique normal at \(0\). It follows that \(0\) belongs to the
interior of the projection of \(X\) onto \(u^\perp\), because a
supporting hyperplane of the projection at \(0\) would give a
support normal at \(0\) tangent to \(u^\perp\).
The projection of the interior of \(X\) equals the interior of the
projection. Indeed, any point in the latter set lies on an open
segment from the projection of a fixed interior point to another
projected point, and the corresponding lifted segment contains
interior points of \(X\). It follows that \(-s_0u\) is interior to
\(X\) for some \(s_0>0\).

Let \(f(y)\) be the depth of the upper boundary, extended by \(+\infty\)
outside the projection. It is closed and convex, with \(f(0)=0\), and
\(\phi=f^*\) by the definition of support. The unique normal at \(0\)
implies \(\partial f(0)=\{0\}\). Subgradients of \(f\) at \(y\) near zero
are uniformly bounded by local Lipschitz continuity and converge to
zero as \(y\to0\), by closedness of the subgradient graph. For
\(0<\delta<\lambda_{\min}(A)\), the inequalities
\(\tfrac12 v^{\mathsf T}(A-\delta I)v\le\phi(v)\le
\tfrac12 v^{\mathsf T}(A+\delta I)v\) near zero yield
\[
 \tfrac12 y^{\mathsf T}(A+\delta I)^{-1}y\le f(y)\le
 \tfrac12 y^{\mathsf T}(A-\delta I)^{-1}y .
\]
For the lower bound, evaluate the conjugate at \(v=(A+\delta I)^{-1}y\).
For the upper bound, take \(v\in\partial f(y)\), so that
\(f(y)=y\cdot v-\phi(v)\), and maximize
\(y\cdot v-\tfrac12v^{\mathsf T}(A-\delta I)v\) over \(v\).
The two quadratic forms converge to the form with matrix \(A^{-1}\)
as \(\delta\downarrow0\). This proves the second-order expansion.
The interior point \(-s_0u\) supplies a point of depth \(s_0\) in
each nearby vertical fibre. For \(s<s_0\) in these fibres,
\(y-su\in X\) is equivalent to \(f(y)\le s\). Since the whole
section lies in this neighborhood for small \(s\), the quadratic
bounds sandwich it between ellipsoids of volumes
\(\omega_d(2s)^\beta\sqrt{\det(A-\delta I)}\) and
\(\omega_d(2s)^\beta\sqrt{\det(A+\delta I)}\).
Letting \(\delta\downarrow0\) gives \eqref{eq:section-volume}.

Conversely, a positive-definite tangent depth expansion implies
uniqueness of the supporting point, since a second supporting point
would give a segment starting there with zero depth. Supporting points for
\(u+v\) approach that point as \(v\to0\), by compactness. Thus the
maximizers in the conjugate formula for \(f^*(v)\) approach zero.
If \(Q>0\) is the depth Hessian, use the lower quadratic bound
\(\tfrac12 y^{\mathsf T}(Q-\delta I)y\) at the maximizers for
an upper bound on \(f^*(v)\). Evaluating at \(y=(Q+\delta I)^{-1}v\)
and using the upper quadratic bound gives the reverse estimate.
This yields the support Hessian \(Q^{-1}\).
\end{proof}

\begin{corollary}\label{cor:laplace}
For almost every \(u\),
\begin{equation}\label{eq:laplace}
 \lim_{t\to\infty} t^{\beta+1}\ee^{-t b_X(u)}F_X(-\ii t u)
  =(2\pi)^\beta\sqrt{s_X(u)} .
\end{equation}
If \(g_K=g_L\), then \(w_K=w_L\) and
\begin{equation}\label{eq:density-product}
 s_K(u)s_K(-u)=s_L(u)s_L(-u)\quad\text{for almost every }u.
\end{equation}
Moreover,
\begin{equation}\label{eq:density-sum}
 s_K(u)+s_K(-u)=s_L(u)+s_L(-u)\quad\text{for almost every }u.
\end{equation}
\end{corollary}

\begin{proof}
Let \(V(s)\) be the section volume in \eqref{eq:section-volume}.
By Fubini,
\[
 \ee^{-t b_X(u)}F_X(-\ii t u)=\int_0^{w_X(u)}\ee^{-ts}V(s)\dd s .
\]
On a fixed small interval at zero one has \(V(s)\le C s^\beta\).
There the change of variable \(v=ts\), followed by dominated
convergence, gives the limit. The integral away from zero is
exponentially small. The constant is
\(2^\beta\omega_d\Gamma(1+\beta)=(2\pi)^\beta\).

The support of \(g_X\) equals \(X-X\), since differences of interior
points have \(g_X>0\) and are dense in \(X-X\). Its support function
is \(w_X\), which gives the width identity. Evaluate
\eqref{eq:cov-product} at \(\zeta=-\ii t u\) and multiply each side
by \(t^{2\beta+2}\ee^{-t w_X(u)}\), with \(X=K\) or \(L\)
respectively. By \eqref{eq:laplace} the limit on the \(X\)-side is
\((2\pi)^{2\beta}\sqrt{s_X(u)s_X(-u)}\) for almost every \(u\).
Squaring the equality of the limits gives \eqref{eq:density-product}.
For \(C^2_+\) bodies this recovers the product identity in
\cite[Proposition~3.1(I)]{BianchiFourier}.

The right directional derivative of \(g_X\) at the origin in
direction \(u\) is minus the \((n-1)\)-volume of the projection
onto \(u^\perp\). Indeed, on each line parallel to \(u\), the
overlap length is \((l-t)_+\) at translation \(tu\), where \(l\)
is the chord length. Dominated convergence gives the derivative.
Cauchy's projection formula identifies the projection function
with one half the spherical cosine transform of \(S_X\). This
transform is injective on even finite measures
\cite[Appendix~C.2]{Gardner}, so \(S_K+S_{-K}=S_L+S_{-L}\).
Taking absolutely continuous parts gives \eqref{eq:density-sum}.
\end{proof}

\section{Averaged stationary phase}\label{sec:stationary}

For \(\operatorname{Re}z>0\), use the holomorphic power of \(z\)
that is positive on the positive real axis. Define
\begin{align}
 D_X(z,u)&=\ii z^{\beta+1}F_X(zu),\label{eq:normalized}\\
 M_X(z,u)&=(2\pi)^\beta
 \left(\ee^{-\ii\pi\beta/2}\sqrt{s_X(u)}\,\ee^{\ii z b_X(u)}
   -\ee^{\ii\pi\beta/2}\sqrt{s_X(-u)}\,\ee^{\ii z a_X(u)}\right).
 \label{eq:model}
\end{align}
For a measurable \(V\subset\Sph\), use the normalized norm
\[
 \|G\|_{R,V}^2=\frac1R\int_V\int_R^{2R}|G(r,u)|^2
                                      \dd r\,\dd\sigma(u).
\]

\begin{proposition}\label{prop:averaged}
Let \(X\) be any convex body. For every \(B,\varepsilon,\eta>0\)
there is a measurable \(V\subset\Sph\), independent of \(R\) and \(v\),
with \(\sigma(\Sph\setminus V)<\varepsilon\) and
\begin{equation}\label{eq:averaged}
 \limsup_{R\to\infty}\sup_{|v|\le B}
 \|D_X(r+\ii v,u)-M_X(r+\ii v,u)\|_{R,V}\le\eta .
\end{equation}
\end{proposition}

Brandolini, Hofmann and Iosevich \cite{BrandoliniHofmannIosevich}
proved an \(O(r^{-(n+1)})\) bound for the spherical mean square of the
Fourier transform of a convex body. In \eqref{eq:averaged}, the angular
exceptional set allows for concentration at facet normals. For example,
for \(X=[-1,1]^n\) one has \(M_X=0\) almost everywhere and
\[
 \|D_X(r,u)\|_{R,\Sph}^2
 =\frac1R\int_{R\le|\xi|\le 2R}|\xi|^2
       \prod_{j=1}^n\left|\frac{2\sin \xi_j}{\xi_j}\right|^2
       \dd\xi .
\]
On the region \(R+1\le\xi_1\le2R-1\), \(|\xi_j|\le 1/2\)
for \(j\ge2\), the integrand is bounded below by a positive
multiple of \(\sin^2\xi_1\). This region lies in the annulus
for large \(R\), so the full-sphere norm has positive liminf.

\subsection{Definite Hessians}

Use orthonormal coordinates \(x_f(y)=(y,f(y))\) on a graph over an
open ball in \(\R^d\). For \(a\in L^2\) compactly supported in the
ball, write
\[
 I_{f,a}(\eta,\lambda)=
 \int a(y)\ee^{\ii(\eta\cdot y+\lambda f(y))}\dd y .
\]
At fixed real \(\lambda\), Plancherel gives
\begin{equation}\label{eq:plancherel}
 \int_{\R^d}|I_{f,a}(\eta,\lambda)|^2\dd\eta
   =(2\pi)^d\|a\|_2^2 .
\end{equation}
The polar coordinate Jacobian for \((\eta,\lambda)=ru\) is \(r^d\).
Using \(2\beta=d\) and integrating \eqref{eq:plancherel} over
\(|\lambda|\le 2R\) gives
\begin{equation}\label{eq:annulus}
 \int_{\Sph}\int_R^{2R}|r^\beta I_{f,a}(ru)|^2
 \dd r\dd\sigma(u)\le 4(2\pi)^d R\|a\|_2^2 .
\end{equation}
A fixed translation of the graph multiplies the real-frequency
integral by a phase of modulus one.

Use a Borel representative for \(a\) and extend it by zero outside
its support. For \(u=(u',u_n)\), suppose that \(y_u\) solves
\(u'+u_n Df(y_u)=0\) at a point with definite Hessian. Here \(u_n\ne0\).
The stationary term at this point is
\begin{equation}\label{eq:graph-model}
 (\mathcal T_{f,r}a)(u)
  =\frac{(2\pi)^\beta a(y_u)\,
   \ee^{\ii r u\cdot x_f(y_u)+\ii\pi\,\sig(u_nD^2 f(y_u))/4}}
   {|u_n|^\beta\sqrt{|\det D^2f(y_u)|}} .
\end{equation}
Here \(\sig\) is the number of positive eigenvalues minus the number
of negative eigenvalues. For a convex or concave graph there is at
most one such point in a given direction. Two points with the same
gradient force affinity along the segment between them, contradicting
a definite quadratic expansion at either point. We use Alexandrov
Hessians for nonsmooth graphs and set the stationary term to zero
when there is no definite point. The area formula below makes the
term independent, almost everywhere in \(u\), of the representative
chosen for \(a\).

\begin{lemma}\label{lem:definite}
Suppose \(a\in L^2\) has compact support in a ball on which \(f\)
is \(C^2\) and its Hessian is uniformly positive definite or
uniformly negative definite. Compute \(\mathcal T_{f,r}\) on that ball. Then
\[
 \frac1R\int_{\Sph}\int_R^{2R}
 |r^\beta I_{f,a}(ru)-(\mathcal T_{f,r}a)(u)|^2
 \dd r\dd\sigma(u)\longrightarrow 0 .
\]
\end{lemma}

\begin{proof}
First take \(a\) smooth. Choose an open ball \(W\) containing
\(\supp a\) whose closure lies in the ball of uniform definiteness.
For a real, smooth, compactly supported even kernel \(\varphi\) of
integral one, put
\(\rho(y)=\tfrac43\varphi(y)-\tfrac13 2^{-d}\varphi(y/2)\).
This kernel has integral one and vanishing first and second moments.
In particular convolution by \(\rho_h(y)=h^{-d}\rho(y/h)\) fixes
polynomials of degree at most two. Take \(h=R^{-1/2}\) and
\(f_h=f*\rho_h\) on a fixed neighborhood of \(\overline W\).
Uniformly there,
\begin{equation}\label{eq:mollifier}
 \begin{gathered}
 \|f_h-f\|_\infty=o(h^2),\qquad \|Df_h-Df\|_\infty=O(h),\\
 \|D^k f_h\|_\infty=O_k(h^{2-k})\quad(k\ge 2).
 \end{gathered}
\end{equation}
The first estimate follows by integrating the quadratic Taylor
expansion and using uniform continuity of the Hessian. The second
uses the Lipschitz bound for \(Df\), and the last follows by
differentiating the convolution of \(D^2 f\). For \(|\lambda|\le 2R\)
one has \(|\lambda|\|f_h-f\|_\infty=o(1)\), so
\(\|a(\ee^{\ii\lambda f_h}-\ee^{\ii\lambda f})\|_2=o(1)\) uniformly.
Plancherel on each \(\lambda\)-slice, followed by integration over
the annulus as in \eqref{eq:annulus}, shows that replacing \(f\)
by \(f_h\) costs \(o(1)\) in the norm \(\|\cdot\|_{R,\Sph}\).

The gradient map of \(f\) is injective on \(W\) with open image,
and \(|Df(y)-Df(y')|\ge c|y-y'|\) there. This follows from the
definite Hessian bounds by integrating along the line segment.
The inverse function theorem gives openness. When a
stationary point \(y_u\) lies in \(W\), one has
\(|u_n|=(1+|Df(y_u)|^2)^{-1/2}\ge c'>0\).
Use \(y=y_u+hq\) and write
\(\phi(q)=r(u'\cdot(y_u+hq)+u_n f_h(y_u+hq))\).
The rescaled gradient is
\[
 \nabla_q\phi(q)=rh\,u_n\bigl(Df_h(y_u+hq)-Df(y_u)\bigr).
\]
By \eqref{eq:mollifier} and the gradient lower bound,
\[
 |\nabla_q\phi(q)|\ge c_1|q|-c_2,\qquad
 |\partial_q^\alpha\phi(q)|\le C_\alpha\quad(|\alpha|\ge 2),
\]
for \(R\le r\le 2R\) and \(y_u+hq\) in the amplitude support.
The same bounds hold on a neighborhood of that support within \(W\).
The prefactor \(r^\beta h^d=(r/R)^\beta\) is bounded. To estimate
the tail, multiply the rescaled amplitude by a smooth cutoff
that vanishes for \(|q|\le A\) and equals one for \(|q|\ge2A\).
For large \(A\), the vector field
\[
 V_\phi=\frac{\nabla_q\phi}{\ii|\nabla_q\phi|^2}
\]
and all its derivatives of fixed order are \(O(|q|^{-1})\)
on this region where the amplitude is supported. This follows
by the chain rule, since the order-\(k\) derivatives of
\(v\mapsto v/|v|^2\) are homogeneous of degree \(-1-k\) and the
phase derivatives of order at least two are bounded. The operator
\(V_\phi\cdot\nabla_q\) fixes \(\ee^{\ii\phi}\). Applying its
formal transpose \(N\) times to the amplitude with cutoff yields
terms each containing \(N\) vector-field factors or their
derivatives. The remaining derivatives of the amplitude and
cutoff are bounded independently of \(h\le1\) and \(A\ge1\).
For \(N>d\) the tail is bounded by the integral of
\(C_N |q|^{-N}\) over \(|q|\ge A\), which is \(O_N(A^{d-N})\).

On bounded \(q\)-sets, the phase relative to
\(r u\cdot x_f(y_u)\) is
\[
 \tfrac12 (r/R)\,u_n q^{\mathsf T}D^2f(y_u)q+o(1).
\]
This follows from \eqref{eq:mollifier}, stationarity, and the
quadratic Taylor expansion of \(f\), uniformly in \(u\) with
\(y_u\in W\) and \(R\le r\le 2R\). The amplitude converges
uniformly there to \(a(y_u)\) on each bounded \(q\)-set.
The tail bound just proved also holds for the quadratic phase
with a factor \(\ee^{-\epsilon|q|^2}\), \(0<\epsilon\le 1\), since
its derivatives of fixed order are uniformly bounded. Therefore the
quadratic oscillatory integral defined by smooth cutoffs has the
same value as the limit of the Gaussian-regularized integrals.
For each eigenvalue \(\mu\ne0\) of \(u_nD^2 f(y_u)\), the
one-dimensional Gaussian factor in the limit is
\[
 \left(\frac{2\pi}{(r/R)|\mu|}\right)^{1/2}
 \ee^{\ii\pi\operatorname{sgn}(\mu)/4}.
\]
Multiplying these factors and cancelling \((r/R)^{d/2}\)
gives \eqref{eq:graph-model}. Taking \(R\to\infty\) with \(A\)
fixed and then \(A\to\infty\) is justified by the uniform tail
bounds. The estimate includes stationary points outside the
amplitude support, where \(a(y_u)=0\).

For directions with no stationary point in \(W\), the size of
\(u'+u_nDf(y)\) has a uniformly positive lower bound on the
support. Otherwise a convergent subsequence of directions and
support points would give a stationary point in \(W\), and
openness of the gradient image would give stationary points in \(W\)
for the nearby directions. In coordinates \(y=hq\), the phase
gradient for \(f_h\) is now bounded below by \(c h^{-1}\).
The vector field and its derivatives are \(O(h)\) on the scaled
support. The same integrations by parts give \(O(h^{N-d})\) for the
normalized integral, since the scaled support has volume \(O(h^{-d})\).
Thus the normalized smoothed integral converges to the model
with an error uniform in \(u\) and \(R\le r\le 2R\). The
Plancherel comparison proves the assertion for smooth \(a\).

For the \(L^2\) extension, the two maps
\[
 y\longmapsto \pm\frac{(-Df(y),1)}{\sqrt{1+|Df(y)|^2}}
\]
have spherical area Jacobian
\(|\det D^2f(y)|(1+|Df(y)|^2)^{-(d+1)/2}\).
The exponent follows by differentiating the map
\(p\mapsto(-p,1)/\sqrt{1+|p|^2}\). Its squared length factors
are \((1+|p|^2)^{-1}\) in the \(d-1\) directions perpendicular
to \(p\) and \((1+|p|^2)^{-2}\) in its direction. The area formula
\cite[Section~3.3]{EvansGariepy} applies to each normal map.
Multiplication by the Jacobian cancels the factor
\(|\det D^2f|^{-1}\) in the squared modulus of the stationary term
and changes \(|u_n|^{-2\beta}\) to \((1+|Df|^2)^{-1/2}\).
Summing over the two signs gives
\begin{equation}\label{eq:stationary-l2}
 \|\mathcal T_{f,r}a\|_{L^2(\sigma)}^2
 =2(2\pi)^d\int |a(y)|^2(1+|Df(y)|^2)^{-1/2}\dd y .
\end{equation}
The resulting bound depends only on \(d\) and \(\|a\|_2\).
Approximation by smooth amplitudes in \(L^2\), together with
\eqref{eq:annulus}, completes the proof.
\end{proof}

\subsection{Localization for a Lipschitz graph}

\begin{lemma}\label{lem:localization}
If \(f\) is Lipschitz on the graph domain and \(a\in L^2\)
is compactly supported there, then for \(\psi\in C^\infty_c(\R^d)\)
\begin{equation}\label{eq:localization}
 \lim_{|\lambda|\to\infty}
 \int_{\R^d}\psi(\eta/\lambda)|I_{f,a}(\eta,\lambda)|^2\dd\eta
  =(2\pi)^d\int |a(y)|^2\psi(-Df(y))\dd y .
\end{equation}
\end{lemma}

\begin{proof}
Extend \(f\) as a Lipschitz function outside the compact region in
use and \(a\) by zero. Expand the square and, for \(\lambda\ne0\),
set \(\eta=\lambda t\) and \(p=\lambda(y-y')\). The Jacobians
\(|\lambda|^d\) and \(|\lambda|^{-d}\) cancel. With
\(\Psi(p)=\int\psi(t)\ee^{\ii t\cdot p}\dd t\), the result is
the integral against \(\Psi(p)\) of
\[
 \int a(y)\overline{a(y-p/\lambda)}
       \ee^{\ii\lambda(f(y)-f(y-p/\lambda))}\dd y .
\]
For fixed \(p\), the phase converges to \(Df(y)\cdot p\) for
almost every \(y\). Translation continuity in \(L^2\) replaces
\(a(y-p/\lambda)\) by \(a(y)\) at a cost tending to zero.
Dominated convergence first with respect to \(|a(y)|^2\dd y\)
and then against the integrable function \(|\Psi|\) is justified
by the bound \(\|a\|_2^2\) for the inner integral. Fourier
inversion gives \eqref{eq:localization}, with the displayed sign.
\end{proof}

\subsection{Convex graph approximation}

\begin{lemma}\label{lem:rough-graph}
Let \(f\) be a Lipschitz convex or concave function on the graph ball
and \(a\in L^2\) compactly supported there. Let \(\Omega_{\mathrm{def}}\)
be the set of points with definite Alexandrov Hessians on this ball.
Then
\begin{equation}\label{eq:rough-model-l2}
 \|\mathcal T_{f,r}a\|_{L^2(\sigma)}^2
 =2(2\pi)^d\int_{\Omega_{\mathrm{def}}}
             \frac{|a(y)|^2}{\sqrt{1+|Df(y)|^2}}\dd y .
\end{equation}
For every \(\varepsilon,\gamma>0\) there is a measurable
\(V\subset\Sph\), with \(\sigma(\Sph\setminus V)<\varepsilon\),
such that
\[
 \limsup_{R\to\infty}
 \bigl\|r^\beta I_{f,a}(ru)-(\mathcal T_{f,r}a)(u)\bigr\|_{R,V}
 \le \gamma .
\]
\end{lemma}

\begin{proof}
On a compact subregion of a Lipschitz convex graph, the points with
Alexandrov expansions are a countable union of sets on each of which
the gradient is Lipschitz. To see this, fix \(C,\delta>0\), with
\(\delta\) smaller than the distance of the subregion to the graph
domain boundary, and consider points \(x\) with
\[
 0\le f(x+h)-f(x)-Df(x)\cdot h\le C|h|^2\qquad(|h|<\delta).
\]
Every point of quadratic expansion belongs to one of these sets
for suitable \(C,\delta\) drawn from countably many choices. If
\(r=|x-y|<\delta/3\), the supporting affine functions at \(x\) and \(y\)
give, for every unit \(e\),
\[
 (Df(y)-Df(x))\cdot e
 \le \frac{f(y+re)-f(x)-Df(x)\cdot(y+re-x)}{r}
 \le 4Cr .
\]
The Lipschitz bound on \(f\) handles pairs separated by at least
\(\delta/3\). Apply the argument to \(-f\) for a concave graph.
Consequently the normal maps take parameter null sets of
quadratically differentiable points to spherical null sets.

By \cite[Proposition~A.1]{EvansGangbo}, for every \(\epsilon>0\)
there is a \(C^2\) function agreeing with \(f\), \(Df\), and the
Alexandrov Hessian of \(f\) outside a set of Lebesgue measure less
than \(\epsilon\). On the compact subregion containing \(\supp a\),
take approximations with \(\epsilon\to0\). Inner regularity gives
countably many compact pieces of agreement covering the part of the
definite set in use up to a null set. On each piece the normal maps
agree with the \(C^1\) maps of the approximant, whose Jacobian is
the one used in \eqref{eq:stationary-l2}. Make the pieces disjoint
by assigning each point to its first piece. Each sign of the normal
map is injective on the definite set, including across the pieces,
and has image in a distinct hemisphere. The omitted points have
spherical null image by the gradient estimate above. The area
formula on the pieces therefore gives \eqref{eq:rough-model-l2}.

Choose one \(C^2\) approximation with sufficiently small exceptional
measure. Within its agreement set choose disjoint compact sets
\(P\) and \(N\) of points with Alexandrov expansions, with definite
Hessian on \(P\) and singular Hessian on \(N\). The exceptional
measure and these sets can be chosen so that
\(\|a\mathbf 1_{(P\cup N)^c}\|_2\) is arbitrarily small, by absolute
continuity and inner regularity of \(|a|^2\dd y\). Cover \(P\) by
finitely many balls of uniform definiteness of the agreeing function.
Partition \(P\) into measurable pieces each contained in a
compact subball of one of those balls. For the amplitude on each
piece, equality of the values of the graph functions gives equality
of the integrals. Equality of their first and second derivatives
gives equality of the models, since the amplitudes vanish off the
piece. Apply Lemma~\ref{lem:definite} to each piece in its ball of
uniform definiteness and add the finitely many estimates. This gives a
vanishing normalized error for \(a\mathbf 1_P\). By
\eqref{eq:annulus} and \eqref{eq:rough-model-l2}, the normalized
error off \(P\cup N\) is at most \(C_d\|a\mathbf 1_{(P\cup N)^c}\|_2\)
for every \(R\) and every angular set.

The two normal images of \(N\) are compact spherical null sets.
Indeed, the normal maps of the agreeing \(C^2\) function are
continuous and have Jacobian zero on \(N\). The area formula
gives spherical measure zero for their images. Remove an open
neighborhood of these images of spherical measure less than
\(\varepsilon\), and let \(V\) be its closed complement. The stationary model
for \(a\mathbf 1_N\) vanishes. For the graph integral with
\(a\mathbf 1_N\), the part with \(|\lambda|<\delta R\) contributes at most
\(2(2\pi)^d\delta\|a\mathbf 1_N\|_2^2\) to the squared norm,
by \eqref{eq:plancherel}. For \(|\lambda|\ge\delta R\) on the
annulus and \(u\in V\), we have \(|u_n|\ge\delta/2\).
The slopes \(\eta/\lambda=u'/u_n\) range over the compact image
of \(V\cap\{|u_n|\ge\delta/2\}\) under the slope map. This image
is disjoint from \(-Df(N)\), since each slope in \(-Df(N)\)
comes from the two removed normal directions above it.
Choose a nonnegative
smooth compactly supported function equal to one on the slope
set and zero near \(-Df(N)\).
Lemma~\ref{lem:localization}, with the amplitude \(a\mathbf 1_N\),
bounds the weighted \(\eta\)-integral by \(o(1)\) uniformly for
\(\delta R\le|\lambda|\le 2R\). The total length of the
\(\lambda\)-range is at most \(4R\).
Letting \(R\to\infty\) and then \(\delta\downarrow0\) shows
that the contribution from \(N\) tends to zero in \(\|\cdot\|_{R,V}\).
The estimates on the three amplitudes prove the lemma.
\end{proof}

\subsection{Boundary integral in the strip}

\begin{proof}[Proof of Proposition~\ref{prop:averaged}]
The divergence theorem on the Lipschitz boundary gives
\begin{equation}\label{eq:divergence}
 \ii z F_X(zu)=\int_{\partial X}
 \ee^{\ii z u\cdot x}\,u\cdot\nu(x)\dd\mathcal H^d(x) .
\end{equation}
Here \(\nu\) is the outer unit normal, defined for
\(\mathcal H^d\)-almost every boundary point. To obtain a graph
chart at \(p\in\partial X\), take the vertical direction from an
interior point \(p_0\) toward \(p\). Their common projection lies
in the interior of the projected body. The vertical fibre contains
the interior point \(p_0\) and has \(p\) as its upper endpoint.
On a smaller ball of the projection the two boundary graphs
are separated, and the upper graph is Lipschitz and concave.
Reversing the vertical axis gives a convex graph. Compactness
gives finitely many charts with a partition of unity compactly
supported in them. On each graph the area element times the
normal is the vector \(\pm(-Df,1)\dd y\) in chart coordinates.
Thus \((u\cdot\nu)\dd\mathcal H^d\) times the partition function
is a sum of terms \(u_j a_j(y)\dd y\) in fixed ambient coordinates,
with bounded compactly supported amplitudes \(a_j\).

For \(z=r+\ii v\), the additional weight
\(\ee^{-v u\cdot x_f(y)}\) in \eqref{eq:divergence} has the
absolutely convergent expansion
\[
 \sum_{\alpha\in\mathbb N^n}
       \frac{(-v)^{|\alpha|}u^\alpha}{\alpha!}\,x_f(y)^\alpha .
\]
In this expansion \(x_f(y)\) is the boundary point in ambient
coordinates, including the rotation and translation of the
chart. If its coordinates on the amplitude support are bounded
by \(M\), then \(\|a_j x_f^\alpha\|_2\le M^{|\alpha|}\|a_j\|_2\).
In the graph estimates, rotate the real frequency variables
with the chart and use rotational invariance of \(\sigma\).
By \eqref{eq:annulus} and \eqref{eq:rough-model-l2}, the sum of the
normalized norms of the terms, for the integrals and their models,
is bounded uniformly in \(R\) and \(|v|\le B\) by a constant
times \(\sum_\alpha(BM)^{|\alpha|}/\alpha!=\ee^{nBM}\).
Choose a finite truncation with tail error less than \(\eta/2\)
in normalized norm, on the full sphere. Apply
Lemma~\ref{lem:rough-graph} to each retained amplitude \(a_jx_f^\alpha\).
Choose the omitted angular measures to sum to less than
\(\varepsilon\) and the individual errors, multiplied by the
uniform bounds for their coefficients, to sum to less than
\(\eta/2\). The intersection of the resulting sets works
uniformly for \(|v|\le B\). By \eqref{eq:annulus} the norms
of the weighted integrals are bounded on the full sphere
uniformly in \(R\) and \(v\). Hence replacing \(r^\beta\) there
by \(z^\beta\) changes the result by \(o(1)\) in normalized norm,
since \(z^\beta/r^\beta=1+O_B(R^{-1})\) on the band.

We now compute the two coefficients of the model. At a
differentiable point in a graph chart there is a unique outer
normal. Indeed, the base point is interior to the projection,
the vertical fibre contains interior points, and the slope of
the graph is unique. Projection to the tangent plane also gives
a graph near this point, by the interior projection argument
in the proof of Lemma~\ref{lem:section}.
Let \(H\) be the graph Hessian at a stationary point \(y_u\).
In orthonormal tangent coordinates the graph's tangent map
\(L\) satisfies \(L^{\mathsf T}L=I+Df(Df)^{\mathsf T}\),
where \(Df\) is written as a column. Its projection to the
tangent plane has the expansion \(t=L(y-y_u)+O(|y-y_u|^2)\),
so \(y-y_u=L^{-1}t+O(|t|^2)\).
The quadratic part of the height in direction \(u\) is
\(\tfrac12(u\cdot e_n)(y-y_u)^{\mathsf T} H(y-y_u)\), where \(e_n\)
is the chart's vertical vector. Thus the Hessian in tangent
coordinates is \((u\cdot e_n)L^{-\mathsf T}HL^{-1}\). The same
invertible change of coordinates, applied to the tangent graph,
gives the converse when the second-order expansion is given
in tangent coordinates. In either case the absolute determinant
of the tangent height Hessian is
\[
 \frac{|\det H|}{(1+|Df|^2)^{(d+2)/2}},
\]
since \(|u\cdot e_n|=(1+|Df|^2)^{-1/2}\).
The factor from \eqref{eq:graph-model} and the surface element is
\[
 \frac{\sqrt{1+|Df|^2}}{|u\cdot e_n|^\beta\sqrt{|\det H|}}
 =\frac{(1+|Df|^2)^{(d+2)/4}}{\sqrt{|\det H|}},
\]
the reciprocal square root of the displayed determinant.

For almost every \(u\) the supporting points in directions \(u\)
and \(-u\) are both unique. By Lemma \ref{lem:section} and
\eqref{eq:area-density}, their reciprocal square roots of
curvature are \(\sqrt{s_X(u)}\) and \(\sqrt{s_X(-u)}\) at
definite jets. If \(A_X(u)\) or \(A_X(-u)\) is singular, there
is no definite jet at that endpoint. The phase Hessian is
negative definite at the upper supporting point and positive
definite at the lower one. The values of \(u\cdot\nu\) are
\(+1\) and \(-1\), respectively. The phase factors in
\eqref{eq:graph-model} are \(\ee^{-\ii\pi d/4}\) at the upper
point and \(\ee^{\ii\pi d/4}\) at the lower point. Reinstating
the complex weight and summing the partition functions therefore
gives precisely \eqref{eq:model}. The estimates on the graph
integrals give \eqref{eq:averaged}.
\end{proof}

\section{Simple zeros and radial counting}\label{sec:zeros}

For \(u\in T_X\), the zeros of the model \eqref{eq:model} are simple:
\[
 q_j^X(u)=\frac{2\pi j+\pi\beta}{w_X(u)}
       +\frac{\ii}{2w_X(u)}\log\frac{s_X(u)}{s_X(-u)},
 \qquad j\in\mathbb Z.
\]
On a direction set \(E\subset T_X\) where both
endpoint densities are bounded above and bounded away from zero,
the heights are bounded. The real spacing of the model zeros is
bounded above and below by positive constants. On any bounded
horizontal strip the model has a uniform positive lower bound in
modulus at any prescribed positive distance from its zeros. In
fact, for every \(j\),
\[
 M_X(z,u)=(2\pi)^\beta\ee^{\ii\pi\beta/2}
 \sqrt{s_X(-u)}\,\ee^{\ii z a_X(u)}
 \bigl(\ee^{\ii w_X(u)(z-q_j^X(u))}-1\bigr).
\]
The modulus of the prefactor is bounded away from zero in the
strip. Choose \(j\) with the closest real part, so that
\(\operatorname{Re}(w_X(u)(z-q_j^X(u)))\in[-\pi,\pi]\).
The values of \(w_X(u)(z-q_j^X(u))\) under consideration lie
in a compact rectangle and stay a positive distance from
the zeros of \(\ee^{\ii z}-1\).

\begin{lemma}\label{lem:good-disks}
Let \(E\subset T_X\) be measurable and satisfy the preceding
endpoint density bounds.
Fix a radius \(\rho>0\) less than one quarter of the infimum of the
model spacing on \(E\), and a threshold \(\tau>0\).
For \(u\in E\), consider closed disks \(B_j(u)\) of radius \(\rho\)
centered at the \(q_j^X(u)\) with
\(R\le\operatorname{Re} q_j^X(u)\le 2R\).
Call a disk bad if
\[
 \sup_{z\in B_j(u)}|D_X(z,u)-M_X(z,u)|>\tau .
\]
The integral over \(E\) of the number of bad disks is \(o(R)\).
\end{lemma}

\begin{proof}
The disks with the same centers and twice the radius are disjoint
for each direction by the choice of \(\rho\). They lie in a fixed
horizontal strip \(|\operatorname{Im}z|\le B\) and, for large \(R\), in
\(R/2\le\operatorname{Re}z\le4R\). For each point of the original
disk, the disk of radius \(\rho\) centered at that point lies
in the enlarged disk. The submean inequality for the squared
modulus of the holomorphic error gives a bound for the supremum
of its square by \(1/(\pi\rho^2)\) times the integral of the
square over the enlarged disk. If \(b_{\mathrm{bad}}(R,u)\) is the
bad count, summing over the disjoint enlarged disks gives
\[
 \pi\rho^2\tau^2 b_{\mathrm{bad}}(R,u)
 \le \int_{-B}^B\int_{R/2}^{4R}
       |D_X(r+\ii v,u)-M_X(r+\ii v,u)|^2\dd r\,\dd v .
\]
Let \(V_*\) be the set from Proposition~\ref{prop:averaged}
with strip bound \(B\) and tolerances \(\varepsilon,\eta\).
Integrate this bound over \(E\cap V_*\).
Apply \eqref{eq:averaged} to the intervals
\([R/2,R]\), \([R,2R]\) and \([2R,4R]\), and integrate in \(v\).
The resulting limsup of the integrated bad count divided by
\(R\) is \(O_{B,\rho}(\eta^2/\tau^2)\).
On \(E\setminus V_*\) the total count is \(O(R)\) per direction
and the angular measure is at most \(\varepsilon\).
Sending \(\varepsilon,\eta\) to zero proves the bound.
The counts are measurable, since each disk supremum
can be taken on a fixed countable dense subset translated by
its measurable center.
\end{proof}

Take \(\tau\) smaller than the uniform lower bound for \(|M_X|\)
on the disk boundaries. Call the disks meeting the error threshold
good. Rouch\'e's theorem gives one zero of \(D_X(z,u)\), counted with
multiplicity, in each good
disk. The normalizing factor in \eqref{eq:normalized} is nonzero
there, so this is a simple zero of \(z\mapsto F_X(zu)\). The symmetry
\begin{equation}\label{eq:real-symmetry}
 F_X(-\overline\zeta)=\overline{F_X(\zeta)}
\end{equation}
gives the corresponding simple zero in the reflected disk across
the imaginary axis. Fix a positive lower bound for the real
parts of the original centers, greater than \(2\rho\), so that
the original disks and the reflected disks are disjoint.
Let \(b(t,u)\) count the good disks and their reflections
that lie entirely in \(|z|\le t\). A disk with center \(q\)
lies inside this circle exactly when \(|q|+\rho\le t\).
Since the heights are bounded, the upper bound for the real
part of \(q\) is \(t-\rho+O(t^{-1})\), uniformly in \(u\).
The real spacing \(2\pi/w_X(u)\) gives
\(w_X(u)t/\pi+O(1)\) disks counting both signs before
subtracting the bad ones. The loss is \(o(t)\) in integral over
\(E\) by summing Lemma \ref{lem:good-disks} over dyadic intervals.
Indeed for every \(\delta>0\), the loss on \([R,2R]\) is at most
\(\delta R\) in integral for all sufficiently large \(R\).
The bounded range contributes \(O(1)\), and the other ranges
contribute \(O(\delta t)\). It follows that
\begin{equation}\label{eq:good-density}
 \int_E b(t,u)\dd\sigma(u)=
  \frac{t}{\pi}\int_E w_X(u)\dd\sigma(u)+o(t).
\end{equation}

Let \(n_X(t,u)\) count the zeros of \(z\mapsto F_X(zu)\)
in \(|z|\le t\) with multiplicity. Bound the modulus by
\(F_X(0)\exp(-a_X(u)\operatorname{Im}z)\) in the upper half-plane
and by \(F_X(0)\exp(-b_X(u)\operatorname{Im}z)\) in the lower one.
On the circle \(z=t\ee^{\ii\theta}\), the upper and lower semicircles
contribute \(-t a_X(u)/\pi\) and \(t b_X(u)/\pi\), respectively, to the
mean of the logarithmic bound after subtracting \(\log F_X(0)\).
Jensen's formula therefore gives
\begin{equation}\label{eq:jensen}
 \int_0^t n_X(s,u)\frac{\dd s}{s}
 \le \frac{w_X(u)t}{\pi}.
\end{equation}
In particular \(n_X(t,u)\le C_X t\) uniformly in \(u\), by
using \eqref{eq:jensen} at \(2t\) and monotonicity.

\subsection{Effective subdivisors}

An effective subdivisor \(\mathcal D\le\Div F_X\) assigns to
each irreducible hypersurface of \(\Div F_X\) a nonnegative
integer at most equal to the multiplicity of that hypersurface.
We use the finite-order divisor theorem of Lelong and Stoll
\cite{Lelong,Stoll} in the form recorded in
\cite[Section~1(d)]{CornalbaGriffiths}. An effective divisor of finite
order in \(\C^n\) is the zero divisor of an entire function of
order at most that of the divisor. In particular, an integrated
count \(O(R)\) gives a representative of order at most one.

Since \(F_X(0)>0\), every subdivisor avoids a neighborhood of
zero. Its integrated count, up to a dimensional normalization, is
\[
 N_{\mathcal D}(R)
  =\int_0^R
       \frac{\operatorname{vol}_{2n-2}(\mathcal D\cap B_{\C^n}(0,t))}
            {t^{2n-1}}\dd t ,
\]
where the hypersurface volume includes multiplicities.
For \(\Div F_X\), Jensen's formula in several variables
\cite[Section~1(c)--(d)]{CornalbaGriffiths} identifies this count,
with the appropriate normalization, with the spherical mean of
\(\log|F_X|\) at radius \(R\) minus \(\log F_X(0)\). It is \(O(R)\)
since
\[
 |F_X(\zeta)|\le F_X(0)\exp\bigl(R_X|\zeta|\bigr),
 \qquad R_X=\max_{x\in X}|x|.
\]
The bound \(\mathcal D\le\Div F_X\) gives \(N_{\mathcal D}(R)=O(R)\).
The divisor theorem gives an entire \(A\) of order at most one
with \(\Div A=\mathcal D\) and \(A(0)\ne0\). If \(\mathcal D=0\),
take \(A=1\).

Write \(n_{\mathcal D}(t,u)\) for the number of zeros of
\(A(zu)\) in \(|z|\le t\), counted with multiplicity. At any
point of a complex line through the origin, local defining
functions for the same divisor differ by a holomorphic unit,
whose restriction stays a unit. Also \(F_X\) is nonzero at the
origin of every such line. Factoring \(F_X\) locally as \(A\)
times a defining function of the complementary divisor, up to
a unit, and restricting this equality to the line gives
additivity of orders even at tangent intersections. Thus the
count is intrinsic to \(\mathcal D\), with
\(n_{\mathcal D}(t,u)\le n_X(t,u)\).
The counts are upper semicontinuous in \((t,u)\). At a given
\((t,u)\), choose a slightly larger circle enclosing the same
zeros and avoiding zeros on its boundary. Its count persists
for nearby directions by the argument principle and bounds the
count in nearby smaller closed disks. In particular the counts
are measurable.

\begin{lemma}\label{lem:sparse}
Suppose \(E\) has positive measure and all the simple zeros
counted by \(b(t,u)\) in \eqref{eq:good-density} lie outside
\(\mathcal D\) on their radial lines. Then
\begin{equation}\label{eq:sparse}
 \int_E n_{\mathcal D}(t,u)\dd\sigma(u)=o(t).
\end{equation}
\end{lemma}

\begin{proof}
The count \(n_X(s,u)\) dominates \(n_{\mathcal D}(s,u)+b(s,u)\).
Integrate \eqref{eq:jensen} over \(E\) and use
\eqref{eq:good-density}. In the latter formula, integrating the
\(o(s)\) error against \(\mathrm ds/s\) gives \(o(t)\): for any
\(\epsilon>0\) it is bounded in modulus by \(\epsilon s\) beyond
a fixed cutoff, and the integral below the cutoff is finite.
Consequently
\[
 \int_0^t\int_E b(s,u)\dd\sigma(u)\frac{\dd s}{s}
 = \frac{t}{\pi}\int_E w_X\dd\sigma+o(t).
\]
The leading terms cancel and give
\[
 0\le \int_0^t\int_E n_{\mathcal D}(s,u)\dd\sigma(u)
       \frac{\dd s}{s}=o(t).
\]
The estimate at \(2t\) bounds
\((\log 2)\int_E n_{\mathcal D}(t,u)\dd\sigma(u)\) by \(o(t)\).
\end{proof}

\section{Growth of factors with sparse radial zeros}\label{sec:sparse}

\begin{proposition}\label{prop:imaginary-growth}
Let \(\mathcal D\le\Div F_X\) be effective and invariant, including
multiplicities, under \(\zeta\mapsto-\overline\zeta\). Suppose
\eqref{eq:sparse} holds on a set \(E\) of positive spherical measure.
For any entire representative \(A\) of order at most one there
is a real linear functional \(\ell_A\) on \(\R^n\) such that
\begin{equation}\label{eq:linear-growth}
 \lim_{r\to\infty}\frac{\log|A(\ii r u)|}{r}=\ell_A(u)
 \qquad(u\in\Sph).
\end{equation}
\end{proposition}

\subsection{Propagation by a polynomial inequality}

\begin{lemma}\label{lem:propagation}
Suppose \(\mathcal D\le\Div F_X\) satisfies \eqref{eq:sparse}.
Let \(A\) represent \(\mathcal D\), with order at most one and
\(A(0)=1\). Put \(P(\zeta)=A(\zeta)A(-\zeta)\). Then
\begin{equation}\label{eq:minimal-type}
 \log\max_{|\zeta|\le R}|P(\zeta)|=o(R)
\end{equation}
and
\begin{equation}\label{eq:uniform-sparsity}
 \sup_{u\in\Sph} n_{\mathcal D}(R,u)=o(R).
\end{equation}
\end{lemma}

\begin{proof}
For each real unit \(u\), \(P(zu)\) is an even entire function
of order at most one, with zero count
\(n_P(t,u)=2n_{\mathcal D}(t,u)\le C t\).
In the one-variable Hadamard factorization
\cite[Chapter~I]{Levin}, pair the roots \(\lambda,-\lambda\) with
multiplicities. The genus-one exponential factors cancel in
each pair. The remaining exponential is constant by evenness,
and the normalization at zero gives
\[
 P(zu)=\prod_{\{\lambda,-\lambda\}}(1-z^2/\lambda^2).
\]
The zero count \(O(t)\) gives \(\sum_\lambda|\lambda|^{-2}<\infty\),
so the product converges locally uniformly.

Taking moduli and integrating by parts in the zero-counting
measure gives
\begin{equation}\label{eq:even-product-bound}
 \log\max_{|z|\le R}|P(zu)|
 \le \tfrac12\int_0^\infty\log(1+R^2/t^2)\dd n_P(t,u)
 =\int_0^\infty \frac{R^2 n_P(t,u)}{t(t^2+R^2)}\dd t .
\end{equation}
There is no boundary contribution at zero, and the bound
\(n_P(t,u)=O(t)\) gives the vanishing boundary term at infinity.
Average over \(E\), divide by \(R\), and substitute \(t=Rs\).
The resulting integrand is
\[
 \frac{1}{1+s^2}\frac{\int_E n_P(Rs,u)\dd\sigma(u)}{Rs}.
\]
It tends to zero for each \(s>0\) by \eqref{eq:sparse}
and is dominated by \(C\sigma(E)/(1+s^2)\).
Consequently the average of the log maximum on the left
of \eqref{eq:even-product-bound} is \(o(R)\).

The log maximum is nonnegative since \(P(0)=1\).
For each \(\delta>0\) and all large \(R\), a subset
\(E_R\subset E\) of measure at least \(\sigma(E)/2\)
satisfies \(\max_{|z|\le R}|P(zu)|\le\ee^{\delta R}\).
Cauchy's estimate for the degree-\(m\) homogeneous Taylor
polynomial \(P_m\) gives
\(|P_m(u)|\le\ee^{\delta R}R^{-m}\) on \(E_R\).
By homogeneity this holds on the cone over \(E_R\) inside the
real unit ball, of volume at least \(\sigma(E)/(2n)\).
The multivariate Remez inequality of Brudnyi and Ganzburg
\cite[Theorem~2 and Eq.~(8)]{BrudnyiGanzburg} gives the bound
\(C^m\ee^{\delta R}R^{-m}\) on the whole real unit ball.
The constant \(C\) depends only on \(n\) and the lower bound on
the cone volume. For a complex polynomial the inequality
applies to the real part of a constant phase multiple of that
polynomial, with the phase chosen at the evaluation point.

For a complex-valued homogeneous polynomial \(Q_m\) of degree
\(m\ge1\), write \(B_m\) for its symmetric multilinear form.
For real unit vectors \(x_1,\dots,x_m\), polarization gives
\[
 B_m(x_1,\dots,x_m)
 =\frac{1}{2^m m!}
   \sum_{\epsilon_j=\pm1}\left(\prod_{j=1}^m\epsilon_j\right)
     Q_m\left(\sum_{j=1}^m\epsilon_jx_j\right).
\]
The summed vector has norm at most \(m\). Homogeneity bounds
\(|B_m|\) on real unit vectors by \(m^m/m!\) times the supremum of
\(|Q_m|\) on the real unit ball. Expand each of the \(m\) arguments
of \(B_m(\zeta,\dots,\zeta)\) into real and imaginary parts of norm
at most one for \(|\zeta|\le1\). Since \(m^m/m!\le\mathrm e^m\),
the resulting complex supremum is at most \((2\mathrm e)^m\) times
the real supremum.
Absorbing this factor into \(C\), the estimates on \(P_m\)
give
\[
 |P_m(\zeta)|\le\ee^{\delta R}(C|\zeta|/R)^m .
\]
Summing the Taylor series on \(|\zeta|\le R/(2C)\) gives
\(|P(\zeta)|\le2\ee^{\delta R}\). Rescaling the radius and letting
\(\delta\downarrow0\) proves \eqref{eq:minimal-type}.
Apply Jensen's formula to \(P(zu)\) at \(2R\). Then
\(\log\max_{|\zeta|\le 2R}|P(\zeta)|\) bounds
\((\log 2)n_P(R,u)\) uniformly in \(u\). By
\eqref{eq:minimal-type} this is \(o(R)\), which proves
\eqref{eq:uniform-sparsity}.
\end{proof}

\subsection{Two bounds for the radial zeros}

\begin{lemma}\label{lem:root-bounds}
The radial zeros \(\lambda\) of \(F_X(zu)\), for \(u\in\Sph\),
lie outside a fixed disk at zero and satisfy
\begin{equation}\label{eq:cone}
 |\operatorname{Re}\lambda|\ge c_n|\lambda|
\end{equation}
for a constant \(c_n>0\). Counting with multiplicity,
\begin{equation}\label{eq:blaschke-tail}
 \sup_{u\in\Sph}\sum_{|\lambda|>s}
    \frac{|\operatorname{Im}\lambda|}{|\lambda|^2}
    \le C_X\frac{1+\log(1+s)}{s}\qquad(s\ge1).
\end{equation}
\end{lemma}

\begin{proof}
The disk at zero follows from
\[
 |F_X(zu)/F_X(0)-1|\le\exp(R_X|z|)-1 .
\]
For the cone use the depth \(t=u\cdot p-a_X(u)\ge0\), \(p\in X\),
from the lower supporting plane, and let \(C(t)\) be the cap
volume up to depth \(t\). A homothety of ratio \(1/k\) about
a point on this plane in \(X\) sends the cap of depth \(kt\)
into the cap of depth \(t\) for \(k\ge1\). Convexity puts the
image inside \(X\), and the volume scales by \(k^{-n}\).
Thus \(C(kt)\le k^n C(t)\).
At \(z=x+\ii y\) with \(y>0\), remove the exponential of
the lower supporting height and normalize by the positive
integral of \(\ee^{-yt}\dd C(t)\). The resulting value is the
expectation of \(\ee^{\ii x t}\) under this normalized measure.
The denominator is at least \(\ee^{-1}C(1/y)>0\).
Split \(yt\) into the ranges \(k\le yt<k+1\) for nonnegative
integers \(k\). The numerator for the expectation of \(yt\)
is at most
\[
 \sum_{k=0}^\infty (k+1)\ee^{-k}C((k+1)/y)
 \le C(1/y)\sum_{k=0}^\infty (k+1)^{n+1}\ee^{-k}.
\]
Therefore the expectation of \(yt\) is bounded by a
constant depending only on \(n\). Since
\(|\ee^{\ii x t}-1|\le |x|t\), the normalized value stays
within distance \(1/2\) of one when \(|x|/y\) is sufficiently
small. Apply the same argument to the other endpoint in the
lower half-plane. The two zero-free cones give \eqref{eq:cone}.

For \eqref{eq:blaschke-tail}, the function
\[
 G(z)=F_X(zu)\ee^{-\ii a_X(u)z}/F_X(0)
\]
has modulus at most one in the upper half-plane. A homothetic
copy of \(X\) with ratio \(\min(1,(s w_X(u))^{-1})\),
centered at a point in the lower support, lies in the cap
of depth \(1/s\). Integration over that cap gives
\[
 G(\ii s)\ge \ee^{-1}\min\{1,(s w_X(u))^{-n}\}
       \ge c_X(1+s)^{-n}>0.
\]
Map the upper half-plane to the disk by \(z\mapsto(z-\ii s)/(z+\ii s)\)
and apply Jensen's formula at its center, letting the disk
radius increase to one. The zeros in the upper half-plane
satisfy
\[
 \sum_{\operatorname{Im}\lambda>0}
 \log\left|\frac{\lambda+\ii s}{\lambda-\ii s}\right|
 \le -\log G(\ii s)\le C_X+n\log(1+s).
\]
The inequality \(-\log r\ge (1-r^2)/2\) for \(0<r\le1\)
bounds each logarithm from below by
\(2s\,\operatorname{Im}\lambda/|\lambda+\ii s|^2\).
For \(|\lambda|>s\) the denominator is at most \(4|\lambda|^2\).
Apply the upper half-plane estimate in direction \(-u\) for the
lower half-plane zeros. This proves \eqref{eq:blaschke-tail}.
\end{proof}

\subsection{Linearity of the imaginary growth}

\begin{proof}[Proof of Proposition~\ref{prop:imaginary-growth}]
Normalize \(A(0)=1\) and \(DA(0)=0\) by dividing by its
value at zero and multiplying by a linear exponential.
This changes the growth in \eqref{eq:linear-growth} by a
real linear functional of \(u\).
By Lemma~\ref{lem:propagation},
\eqref{eq:minimal-type} and \eqref{eq:uniform-sparsity} hold.
For each \(u\) pair the radial roots as
\(\lambda,-\overline\lambda\), including multiplicity.
The symmetry is the one in the hypothesis, and there are no
fixed roots by \eqref{eq:cone}. Define
\[
 Q_u(z)=\prod_{\{\lambda,-\overline\lambda\}}
            (1-z/\lambda)(1+z/\overline\lambda),\qquad
 S(u)=\sum_{\{\lambda,-\overline\lambda\}}
            (1/\lambda-1/\overline\lambda).
\]
In each pair the linear coefficient has absolute value
\(2|\operatorname{Im}\lambda|/|\lambda|^2\), and the
quadratic coefficient has absolute value \(|\lambda|^{-2}\).
The sums converge by the tail bound \eqref{eq:blaschke-tail},
the uniform count \(n_{\mathcal D}(t,u)\le C_Xt\), and
the root-free disk. These bounds are uniform in \(u\) and give
absolute, locally uniform convergence of the paired product in \(z\).
In the genus-one Hadamard product each factor has value one and
derivative zero at zero, so the value and derivative normalizations
remove the prefactor. The two genus-one factors of a pair multiply
to \((1-z/\lambda)(1+z/\overline\lambda)
\exp(z(1/\lambda-1/\overline\lambda))\). This gives
\begin{equation}\label{eq:paired}
 A(zu)=\exp(z S(u))Q_u(z).
\end{equation}
The numbers \(S(u)\) are purely imaginary and uniformly bounded
by \eqref{eq:blaschke-tail} and the count of roots in a fixed disk.

For \(|z|\le R\), bound \(\log|Q_u(z)|\) above by
\[
 \sum_{\{\lambda,-\overline\lambda\}}
 \log\bigl(1+2R|\operatorname{Im}(1/\lambda)|+R^2/|\lambda|^2\bigr).
\]
Use \(\log(1+a+b)\le\log(1+a)+\log(1+b)\) for \(a,b\ge0\).
The sum of the quadratic logarithms is \(o(R)\) uniformly
by the counting integral in \eqref{eq:even-product-bound},
with \(n_{\mathcal D}\) in place of \(n_P\), and
\eqref{eq:uniform-sparsity}. For the linear logarithms,
the pairs with \(|\lambda|>s\) contribute at most
\(2R\sum_{|\lambda|>s}|\operatorname{Im}(1/\lambda)|\).
The remaining pairs cost \(O_s(\log(1+R))\) by the zero count
and the root-free disk. Letting \(s\to\infty\) in
\eqref{eq:blaschke-tail} proves the uniform upper bound
\(\log|Q_u(z)|\le o(R)\) for \(|z|\le R\).

For \(z=\pm\ii R\), each individual factor satisfies
\[
 \left|1-\frac{z}{\lambda}\right|
 =\frac{|\lambda-z|}{|\lambda|}
 \ge\frac{|\operatorname{Re}\lambda|}{|\lambda|}\ge c_n .
\]
The pairs with \(|\lambda|\le2R\) therefore contribute
at least \(-o(R)\) to \(\log|Q_u(z)|\).
For \(|\lambda|>2R\), apply
\(\log|1-w|=-\operatorname{Re}w+O(|w|^2)\) when \(|w|\le 1/2\).
The absolute sum of the paired linear terms is at most
\(2R\sum_{|\lambda|>2R}|\operatorname{Im}(1/\lambda)|=o(R)\).
The remainders are bounded by a constant times
\[
 R^2\sum_{|\lambda|>2R}\frac{1}{|\lambda|^2}
 \ \le\ 2R^2\int_{2R}^\infty\frac{n_{\mathcal D}(t,u)}{t^3}\dd t
 \ =\ o(R)
\]
uniformly, by \eqref{eq:uniform-sparsity}. Thus
\begin{equation}\label{eq:imaginary-Q}
 \log|Q_u(\pm\ii R)|=o(R)
 \qquad\text{uniformly for }u\in\Sph .
\end{equation}
In particular the two imaginary limits in each direction
exist and are opposite, with the positive one
\(\operatorname{Re}(\ii S(u))\). The upper bound for \(Q_u\)
and boundedness of \(S(u)\) give \(\max_{|z|\le R}|A(zu)|\le
\exp(CR)\) for all large \(R\), uniformly in \(u\).
If \(A_m\) is the degree-\(m\) Taylor term of \(A\), Cauchy's
estimate on the real radial lines gives
\(\sup_{|u|\le1,\ u\in\R^n}|A_m(u)|\le\ee^{CR}R^{-m}\).
The polarization bound from the proof of Lemma~\ref{lem:propagation}
gives \(|A_m(\zeta)|\le\ee^{CR}(2\mathrm e|\zeta|/R)^m\).
Summation on \(|\zeta|\le R/(4\mathrm e)\) gives
\(|A(\zeta)|\le2\ee^{CR}\) there, establishing finite
exponential type on \(\C^n\).

Set \(u_R(\zeta)=R^{-1}\log|A(R\zeta)|\). These functions are
subharmonic on \(\R^{2n}\), locally uniformly bounded above,
and \(u_R(0)=0\). Subharmonic compactness
\cite[Theorem~4.1.9]{Hormander} gives a sequence
\(R_j\to\infty\) for which \(u_{R_j}\) converges in
\(L^1_{\mathrm{loc}}\) to a subharmonic function \(v\).
The value at zero excludes local uniform convergence to
\(-\infty\). For every fixed \(T>0\), \eqref{eq:minimal-type}
gives
\[
 \sup_{|\zeta|\le T}\bigl(u_R(\zeta)+u_R(-\zeta)\bigr)
 \le R^{-1}\log\max_{|\xi|\le RT}|P(\xi)|\longrightarrow0.
\]
Passing to the \(L^1_{\mathrm{loc}}\) limit shows that
\(v(\zeta)+v(-\zeta)\le0\) almost everywhere. The submean
inequality for the sum yields the same bound everywhere.
At the origin, \(u_R(0)=0\) and the submean inequality give
\[
 0\le \frac{1}{|B(0,t)|}\int_{B(0,t)}v(\zeta)\dd\zeta
 \qquad(t>0)
\]
on passing to the limit. Upper semicontinuity then gives
\(v(0)\ge0\). The sum has
maximum zero at the origin, so it vanishes everywhere.
Consequently \(-v=v(-\,\cdot\,)\) is subharmonic, and \(v\)
is harmonic. The exponential type bound on \(A\) implies
\(v(\zeta)\le C|\zeta|\) almost everywhere and hence everywhere
by continuity. Oddness gives the corresponding lower bound.
On balls of radius tending to infinity centered at any fixed
point, the interior second-derivative estimate for \(v\) tends
to zero, by this linear growth bound. Thus \(v\) is real linear.

At each \(\zeta\), take the submean bound for \(u_{R_j}\) on a
ball centered at \(\zeta\), pass to the limit of the averages,
and use the mean value property of \(v\). This gives
\(\limsup_{j\to\infty}u_{R_j}(\zeta)\le v(\zeta)\).
For \(\zeta=\pm\ii u\), the limits of \(u_R(\pm\ii u)\) as
\(R\to\infty\) are \(g(u)=\operatorname{Re}(\ii S(u))\) and
\(-g(u)\) by \eqref{eq:paired} and \eqref{eq:imaginary-Q}.
Thus \(g(u)\le v(\ii u)\) and \(-g(u)\le v(-\ii u)=-v(\ii u)\),
which gives equality. This proves \eqref{eq:linear-growth}
with \(\ell_A(u)=v(\ii u)\) under the chosen normalization.
\end{proof}

\section{Determination of the bodies}\label{sec:determination}

For convex bodies \(K,L\), set
\[
 \Delta=\Div F_K-\Div F_L,\qquad
 \mathcal D_K=\Delta_+,\qquad \mathcal D_L=(-\Delta)_+ ,
\]
where positive parts are taken coefficientwise. By
\eqref{eq:real-symmetry}, both effective divisors are invariant
under \(\zeta\mapsto-\overline\zeta\).

\begin{lemma}\label{lem:identification}
If each of \(\mathcal D_K,\mathcal D_L\) satisfies \eqref{eq:sparse}
on some positive-measure set of real directions, then \(K\) and \(L\)
are translates.
\end{lemma}

\begin{proof}
Let \(A_K,A_L\) be their entire representatives of order at most
one, with \(A_K(0)=A_L(0)=1\).
The identity \(\mathcal D_K-\mathcal D_L=\Delta\) makes the
divisors of \(F_K A_L\) and \(F_L A_K\) equal. On each complex
line through zero the restrictions have the same zeros with
multiplicity, by the restriction rule in Section~\ref{sec:zeros}.
Both restricted functions have order at most one. Their quotient
on the line extends through the zeros and is the exponential
of an affine function by Hadamard factorization. In a neighborhood
of zero in \(\C^n\), the quotient is holomorphic and nonvanishing.
Its value \(c\) and its logarithmic differential \(\Lambda\)
at zero fix the constant factor and the linear term on each
line. Varying the line gives
\begin{equation}\label{eq:quotient}
 F_K(\zeta)A_L(\zeta)=c\exp(\Lambda\cdot\zeta)
                 F_L(\zeta)A_K(\zeta)
 \qquad(\zeta\in\C^n)
\end{equation}
for \(c\ne0\) and \(\Lambda\in\C^n\).

For every real unit \(u\),
\begin{equation}\label{eq:support-growth}
 \lim_{r\to\infty}r^{-1}\log F_X(-\ii r u)=h_X(u).
\end{equation}
The integral is positive and is at most \(F_X(0)\ee^{r h_X(u)}\).
A fixed cap of depth \(\delta>0\) has positive volume and gives
a lower bound of that volume times \(\ee^{r(h_X(u)-\delta)}\).
Letting \(\delta\downarrow0\) proves \eqref{eq:support-growth}.
The functions \(F_X(\pm\ii r u)\) are positive, so the two
subdivisors also avoid these rays. Evaluate \eqref{eq:quotient}
at \(-\ii r u\), take logarithms of moduli, and divide by \(r\).
Proposition~\ref{prop:imaginary-growth} and \eqref{eq:support-growth}
give
\[
 h_K(u)-h_L(u)
 =\operatorname{Re}(-\ii\Lambda\cdot u)
    +\ell_{A_K}(-u)-\ell_{A_L}(-u).
\]
The right-hand side is a real linear functional of \(u\).
Support functions determine convex bodies, and adding a linear
functional to a support function translates the body.
\end{proof}

\begin{lemma}\label{lem:dominant-endpoint}
Let \(E\subset\Sph\) be measurable and suppose that
\(0<m\le s_X(-u)\le M<\infty\) and \(s_X(u)\le q_0^2s_X(-u)\)
almost everywhere on \(E\), for some \(0\le q_0<1\). The number of
zeros of \(F_X(zu)\) in \(|z|\le R\), \(\operatorname{Im}z\ge0\),
integrated over \(E\) with multiplicities, is \(o(R)\).
\end{lemma}

\begin{proof}
Set \(a=a_X(u)\), \(p=\beta+1\), and \(c(u)=(2\pi)^\beta\sqrt{s_X(-u)}\).
Choose \(B>0\) so small that \(q_0\exp(B\sup w_X)<1\).
Use the analytic function
\[
 G_u(z)=c(u)^{-1}\bigl(-\ii(z+\ii(B+1))\bigr)^p
            \ee^{-\ii a z} F_X(zu)
 \qquad(\operatorname{Im}z\ge -B),
\]
where the power is evaluated using the logarithm on the right
half-plane. The multiplier is nonzero there. By
\eqref{eq:laplace} in direction \(-u\), \(|G_u(\ii R)|\to1\)
for almost every \(u\in E\). On the line \(\operatorname{Im}z=-B\)
define
\[
 \theta(u)=\ee^{-\ii\pi\beta+B w_X(u)}
                 \sqrt{s_X(u)/s_X(-u)},\qquad
 H_u(x)=|1-\theta(u)\ee^{\ii w_X(u)|x|}|.
\]
There is a fixed \(q<1\) with \(|\theta(u)|\le q\), hence
\(1-q\le H_u\le1+q\). By Proposition~\ref{prop:averaged}, for any
\(\varepsilon,\eta>0\) there is \(V\subset\Sph\) with
\(\sigma(\Sph\setminus V)<\varepsilon\) such that
\begin{equation}\label{eq:dominant-band}
 \limsup_{T\to\infty}\frac{1}{T}\int_{E\cap V}\int_{T<|x|<2T}
    \bigl(|G_u(x-\ii B)|-H_u(x)\bigr)^2\dd x\,\dd\sigma(u)
 \le C\eta^2 .
\end{equation}
For \(x>0\), the normalized stationary model has modulus
\((|x+\ii|/|x-\ii B|)^p H_u(x)\). The prefactor tends to one
uniformly as \(x\to\infty\), and the multiplier of the error in
\eqref{eq:averaged} is bounded for \(x\ge1\).
The negative band has the same modulus by
\(F_X(-\overline\zeta)=\overline{F_X(\zeta)}\).

After deleting a further set of measure at most \(\varepsilon\)
from \(E\cap V\), write \(E'\) for the remaining set. Egorov's theorem,
applied to the limits at integer \(R\), gives
\(\log|G_u(\ii R)|\to0\) uniformly on \(E'\) along those integers.
The Poisson--Jensen inequality in the half-plane above
\(\operatorname{Im}z=-B\), centered at \(\ii R\), gives
\begin{align}
 \sum_{\operatorname{Im}\lambda>-B}
    \log\left|\frac{\lambda+\ii(R+2B)}{\lambda-\ii R}\right|
 &\le \int_{\R}P_{R+B}(x)\log |G_u(x-\ii B)|\dd x \notag\\
 &\hspace{2em}{}-\log|G_u(\ii R)|. \label{eq:dominant-jensen}
\end{align}
Here \(P_t(x)=t/(\pi(x^2+t^2))\), and the sum is over the radial
zeros with multiplicities.
To justify the inequality, \(G_u\) is analytic near each finite
point of the boundary line and has at most polynomial growth in
the closed half-plane: the transform after multiplication by
\(\ee^{-\ii az}\) is bounded there by
\(\vol(X)\exp(Bw_X(u))\). Compose with the disk map sending \(0\)
to \(\ii R\) and apply the disk Jensen formula. The positive
logarithms of the composed function on concentric circles are
bounded by an integrable function of the angle, using the
polynomial growth and
\(|1-\rho\,\ee^{\ii\theta}|\ge c|\theta|\) for \(1/2\le\rho<1\)
and \(|\theta|\le\pi\). Fatou's lemma applied to the difference
between that upper bound and the integrand gives the inequality
as \(\rho\uparrow1\). The image of the angular probability measure
is the Poisson kernel on the line.

The Poisson integral of \(\log H_u\) tends to zero uniformly
in \(u\in E\). To see this, expand
\(\log H_u(x)=-\operatorname{Re}\sum_{k\ge1}
\theta(u)^k\ee^{\ii k w_X(u)|x|}/k\).
Integration by parts on \(x>0\) gives
\[
  \left|\int_0^\infty P_t(x)\ee^{\ii k w_X(u)x}\dd x\right|
     \le \frac{2P_t(0)}{k\inf w_X}.
\]
The series converges absolutely and its weighted integral is
\(O(t^{-1})\).
Also \(\log v\le\log H+(v-H)/H\) for \(v,H>0\).
By \eqref{eq:dominant-band} and Cauchy--Schwarz, the integral of
\(\bigl||G_u|-H_u\bigr|\) over any sufficiently large dyadic band
\(T<|x|<2T\) and \(E'\) is bounded by \(C\eta T\). Multiplying
by the maximum of the Poisson kernel on each band and summing
costs at most \(C\eta\), since
\(\sum_{j\ge0} (R+B)2^j/((2^j)^2+(R+B)^2)\) is bounded.
The contribution from a fixed bounded range tends to zero since
\(H_u\) and \(F_X\) are uniformly bounded there and \(c(u)\) is
uniformly bounded away from zero.
Thus after integration over \(E'\) the right-hand side of
\eqref{eq:dominant-jensen} has limsup at most \(C\eta\).

For a zero with \(|\lambda|\le R\) and
\(y=\operatorname{Im}\lambda\ge0\),
the difference of the squared numerator and denominator in its
logarithm is \(4(R+B)(y+B)\). The denominator is at most \(4R^2\),
and \(y+B\ge B\). Each such zero therefore contributes at least
\(\tfrac12\log(1+B/R)\), which is bounded below by \(c_B/R\)
for \(R\ge1\). Consequently the upper limit of the desired
integrated count divided by \(R\), on \(E'\), is at most
\(C_B\eta\). On \(E\setminus E'\) the uniform Jensen count
costs at most \(2C_X\varepsilon R\). Letting \(\eta\) and
\(\varepsilon\) tend to zero proves the claim along integers,
and monotonicity of the count extends it to all \(R\).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:covariogram}]
Since \(U_K\) has positive measure, a positive-measure set has
\(s_K(-u)>s_K(u)\). On a positive-measure subset \(E\) we have
\(m\le s_K(-u)\le M\) and \(s_K(u)\le q_0^2s_K(-u)\) for some
\(0<m\le M<\infty\) and \(0\le q_0<1\): the sets given by
\(m=1/j\), \(M=j\), \(q_0=1-1/j\) exhaust the strict inequality.
By \eqref{eq:density-product} and \eqref{eq:density-sum},
the unordered pairs of densities for \(K,L\) coincide almost
everywhere. After restricting \(E\) to a positive-measure subset
and, if necessary, reflecting \(L\), we have
\(s_L(-u)=s_K(-u)\) and \(s_L(u)=s_K(u)\) there.

The divisor identity \(\Delta+j^*\Delta=0\), for \(j(\zeta)=-\zeta\),
gives \(\mathcal D_L=j^*\mathcal D_K\).
In \(|z|\le R\) the zeros of \(\mathcal D_K\) in the upper
half-plane and on the real line are bounded in number by the
zeros of \(F_K(zu)\) there. Negation maps the zeros in the open
lower half-plane with multiplicities to zeros of \(\mathcal D_L\)
in the upper half-plane, where their number is bounded by the
zeros of \(F_L(zu)\). Lemma~\ref{lem:dominant-endpoint} for both
bodies shows that the total count is \(o(R)\) in integral over
\(E\). The counts for \(\mathcal D_K,\mathcal D_L\) agree in
centered disks. Lemma~\ref{lem:identification} now proves
that \(K,L\) are translates after the possible reflection.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:positive}]
If \(\sigma(U_K)>0\), apply Theorem \ref{thm:covariogram}.
Otherwise the definition of \(U_K\) gives
\(s_K(u)=s_K(-u)\) almost everywhere. Absolute continuity
then gives \(S_K=S_{-K}\), and Minkowski uniqueness
\cite[Theorem~7.2.1]{Schneider} makes \(K\) centrally symmetric.
Centrally symmetric convex bodies are determined by their
covariograms, as in \cite[Theorem~5.3]{BianchiSurvey}.
For the convex competitors here, equality of covariograms gives
\(K-K=L-L\) and \(\vol_n(K)=\vol_n(L)\). Hence
\[
 \vol_n(L-L)=\vol_n(K-K)=2^n\vol_n(K)=2^n\vol_n(L).
\]
This is equality in Brunn--Minkowski for \(L\) and \(-L\)
\cite[Section~7.1]{Schneider}. The bodies are homothetic,
and equal volume makes them translates, so \(L\) is centrally
symmetric. For each centrally symmetric body \(X\) with center
\(c_X\), one has \(X-X=2(X-c_X)\), which identifies \(L\) and
\(K\) up to translation.

If \(h_{K-K}\) is \(C^{1,1}\), the summand \(h_K\) is also
\(C^{1,1}\) by \cite[Proposition~2.5]{Howard}. The inverse support
map \(u\mapsto\nabla_{\Sph}h_K(u)+h_K(u)u\) is then Lipschitz.
The boundary points with outer normal in a spherical null set
lie in its image of that set, which is null for boundary area.
Thus \(S_K\) is absolutely continuous. If \(K\) has constant
width \(w\), then \(h_{K-K}=w\) on \(\Sph\).

For \(C^2_+\) bodies every normal has a unique supporting point,
since a boundary segment would contradict positive curvature.
The Gauss map is a \(C^1\) diffeomorphism onto the sphere,
its tangential derivative being the positive-definite
curvature operator. Changing variables gives the continuous
positive density \(s_X\) as the reciprocal of the Gauss curvature.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:zero-set}]
Choose a positive-measure subset of \(T_K\) with uniform endpoint
density bounds and apply Lemma~\ref{lem:good-disks}.
At any resulting simple radial zero \(\zeta_0=z u\),
\(\partial_u F_K(\zeta_0)\ne0\). The holomorphic inverse
function theorem supplies local coordinates \(w\) in which
\(w_1=F_K\), and the local divisor of \(F_K\) is \(w_1=0\)
with multiplicity one. Equality of the zero sets gives
\(F_L(0,w_2,\ldots,w_n)=0\) in these coordinates, so the
power series in \(w_1\) shows that \(w_1\) divides \(F_L\).
The zeros counted in \eqref{eq:good-density}, including the
reflected ones, avoid the support of \(\mathcal D_K\).
Lemma~\ref{lem:sparse} applies to that divisor.
Exchanging \(K\) and \(L\) proves \eqref{eq:sparse} for
\(\mathcal D_L\) on a positive-measure subset of \(T_L\).
Lemma~\ref{lem:identification} uses the two sets of directions
independently and yields the claimed translation.
\end{proof}

\section{Width and ordered curvature ratio in dimension three}\label{sec:ratio}

\begin{proof}[Proof of Theorem \ref{thm:ratio}]
Let \(p=h_K-h_L\) and
\(P(x)=|x|p(x/|x|)\) for \(x\ne0\), with \(P(0)=0\).
The width identity holds everywhere by continuity, so \(p\) and
\(P\) are odd. Identify the
tangent planes at \(u\) and \(-u\) with the same Euclidean
plane \(u^\perp\), and set \(A_p(u)=A_K(u)-A_L(u)\).
The homogeneous extension is \(C^{1,1}_{\mathrm{loc}}\) off the
origin. Its Hessian has radial row and column zero and tangent
block \(|x|^{-1}A_p(x/|x|)\) almost everywhere, as in
Section~\ref{sec:geometry}. Apply the chain rule twice to
\(P(-x)=-P(x)\) to obtain \(D^2P(-x)=-D^2P(x)\) at points of
twice differentiability in both directions. Restriction to the
tangent plane yields \(A_p(-u)=-A_p(u)\) almost everywhere.
For \(0\le t\le1\) let \(R_t(u)=(1-t)A_L(u)+t A_K(u)\).
Use \eqref{eq:area-density} at \(u\) and \(-u\) to write the
logarithm of the ratio identity as
\[
 [\log\det R_t(u)-\log\det R_t(-u)]_{t=0}^{t=1}=0.
\]
Jacobi's determinant formula and integration in \(t\) give
\[
 0=\operatorname{tr}\!\left[
   \left(\int_0^1\bigl(R_t(u)^{-1}+R_t(-u)^{-1}\bigr)\dd t\right)
        A_p(u)\right] .
\]
The plus sign comes from \(A_p(-u)=-A_p(u)\).
The \(C^{1,1}\) bound and positivity give
\(mI\le R_t(\pm u)\le MI\) uniformly almost everywhere,
for some \(0<m\le M<\infty\). The matrix in parentheses
is bounded between \(2M^{-1}I\) and \(2m^{-1}I\).
For \(u=x/|x|\), let \(B(x)\) have this matrix on \(u^\perp\)
and eigenvalue one on the radial direction. Set \(B=I\) on
the exceptional null set, including at zero. This gives a
measurable uniformly elliptic coefficient field and
\(\operatorname{tr}(B(x)D^2P(x))=0\) almost everywhere.

The bounds \(|P(x)|\le C|x|\), \(|DP(x)|\le C\), and
\(|D^2P(x)|\le C/|x|\) hold off the origin, with the Hessian
bound holding almost everywhere. In dimension three
\(\int_{|x|\le1}|x|^{-2}\dd x<\infty\).
To see that these derivatives are also weak derivatives
across zero, integrate by parts outside the ball of radius
\(\varepsilon\). The first-derivative boundary term is
\(O(\varepsilon^3)\) by the bound on \(P\), and the boundary
term for the derivative of \(DP\) is \(O(\varepsilon^2)\).
Both vanish in the limit, so \(P\in W^{2,2}_{\mathrm{loc}}(\R^3)\)
and is an order-one homogeneous strong solution of the
uniformly elliptic equation. Theorem~1.1 of Han, Nadirashvili
and Yuan \cite{HanNadirashviliYuan} gives that \(P\) is linear,
which amounts to translating the body.

Finally, for a \(C^2_+\) boundary the inverse Gauss map
\(p_X(u)=\nabla_{\Sph}h_X(u)+h_X(u)u\) is \(C^1\).
This identity gives \(h_X\in C^2\), and its matrix \(A_X\)
is the inverse of the Gauss map differential. Compactness
therefore gives the uniform positive lower bound in the
hypotheses.
\end{proof}

\section*{AI assistance}
OpenAI Codex assisted with literature searches, proof development
and checking, and preparation of the manuscript.


\begin{thebibliography}{99}
\raggedright

\bibitem{AverkovBianchi}
G.~Averkov and G.~Bianchi, \emph{Confirmation of Matheron's
conjecture on the covariogram of a planar convex body},
J.~Eur. Math. Soc. \textbf{11} (2009), 1187--1202.
\doi{10.4171/JEMS/179}.

\bibitem{AverkovBianchiRestricted}
G.~Averkov and G.~Bianchi, \emph{Retrieving convex bodies from
restricted covariogram functions}, Adv. Appl. Probab. \textbf{39}
(2007), 613--629.
\doi{10.1239/aap/1189518630}.

\bibitem{Bianchi2005}
G.~Bianchi, \emph{Matheron's conjecture for the covariogram problem},
J.~London Math. Soc. (2) \textbf{71} (2005), 203--220.
\doi{10.1112/S0024610704006039}.

\bibitem{BianchiProblems}
G.~Bianchi, \emph{Some open problems regarding the determination of a
set from its covariogram}, Le Matematiche \textbf{60} (2005), no.~2,
247--257.
\href{https://lematematiche.dmi.unict.it/index.php/lematematiche/article/view/148}{Journal record}.

\bibitem{BianchiPolytopes}
G.~Bianchi, \emph{The covariogram determines three-dimensional convex
polytopes}, Adv. Math. \textbf{220} (2009), 1771--1808.
\doi{10.1016/j.aim.2008.11.011}.

\bibitem{BianchiFourier}
G.~Bianchi, \emph{The covariogram and Fourier--Laplace transform in
\(\C^n\)}, Proc. Lond. Math. Soc. (3) \textbf{113} (2016), 1--23.
\doi{10.1112/plms/pdw020}.

\bibitem{BianchiSurvey}
G.~Bianchi, \emph{The covariogram problem}, in \emph{Harmonic Analysis
and Convexity}, A.~Koldobsky and A.~Volberg (eds.), Adv. Anal. Geom.,
vol.~9, De Gruyter, Berlin, 2023, pp.~37--82.
\doi{10.1515/9783110775389-002}.

\bibitem{BianchiSegalaVolcic}
G.~Bianchi, F.~Segala and A.~Vol\v{c}i\v{c},
\emph{The solution of the covariogram problem for plane
\(C^2_+\) convex bodies}, J.~Differential Geom. \textbf{60}
(2002), 177--198.
\doi{10.4310/jdg/1090351101}.

\bibitem{BrandoliniHofmannIosevich}
L.~Brandolini, S.~Hofmann and A.~Iosevich, \emph{Sharp rate of average
decay of the Fourier transform of a bounded set}, Geom. Funct. Anal.
\textbf{13} (2003), 671--680.
\doi{10.1007/s00039-003-0426-7}.

\bibitem{BrudnyiGanzburg}
Yu.~A.~Brudnyi and M.~I.~Ganzburg, \emph{On an extremal problem
for polynomials in \(n\) variables}, Math. USSR-Izv. \textbf{7}
(1973), 345--356.
\doi{10.1070/IM1973v007n02ABEH001941}.

\bibitem{ColesantiHug}
A.~Colesanti and D.~Hug, \emph{Hessian measures of convex functions
and applications to area measures}, J.~London Math. Soc. (2)
\textbf{71} (2005), 221--235.
\doi{10.1112/S0024610704005915}.

\bibitem{ColesantiHugSupport}
A.~Colesanti and D.~Hug, \emph{Hessian measures of semi-convex
functions and applications to support measures of convex bodies},
Manuscripta Math. \textbf{101} (2000), 209--238.
\doi{10.1007/s002290050015}.

\bibitem{CornalbaGriffiths}
M.~Cornalba and P.~A.~Griffiths, \emph{Analytic cycles and vector
bundles on non-compact algebraic varieties}, Invent. Math.
\textbf{28} (1975), 1--106.
\doi{10.1007/BF01389905}.

\bibitem{EvansGangbo}
L.~C.~Evans and W.~Gangbo, \emph{Differential equations methods
for the Monge--Kantorovich mass transfer problem}, Mem. Amer.
Math. Soc. \textbf{137} (1999), no.~653.
\doi{10.1090/memo/0653}.

\bibitem{EvansGariepy}
L.~C.~Evans and R.~F.~Gariepy, \emph{Measure Theory and Fine
Properties of Functions}, CRC Press, Boca Raton, FL, 1992.

\bibitem{Gardner}
R.~J.~Gardner, \emph{Geometric Tomography}, second edition,
Cambridge University Press, Cambridge, 2006.
\doi{10.1017/CBO9781107341029}.

\bibitem{HanNadirashviliYuan}
Q.~Han, N.~Nadirashvili and Y.~Yuan, \emph{Linearity of homogeneous
order-one solutions to elliptic equations in dimension three},
Comm. Pure Appl. Math. \textbf{56} (2003), 425--432.
\doi{10.1002/cpa.10064}.

\bibitem{Hormander}
L.~H\"ormander, \emph{The Analysis of Linear Partial Differential
Operators I. Distribution Theory and Fourier Analysis},
2nd ed., Springer-Verlag, Berlin, 1990.

\bibitem{Howard}
R.~Howard, \emph{Convex bodies of constant width and constant
brightness}, Adv. Math. \textbf{204} (2006), 241--261.
\doi{10.1016/j.aim.2005.05.015}.

\bibitem{Kobayashi1986}
T.~Kobayashi, \emph{The null variety of the Fourier--Laplace transform
of the characteristic function of a bounded domain}, Seminar Reports
of Unitary Representation \textbf{6} (1986), 1--18 (in Japanese).

\bibitem{Kobayashi1989}
T.~Kobayashi, \emph{Asymptotic behaviour of the null variety for a
convex domain in a non-positively curved space form}, J.~Fac. Sci.
Univ. Tokyo Sect. IA Math. \textbf{36} (1989), no.~3, 389--478.
\href{https://www.ms.u-tokyo.ac.jp/~toshi/texpdf/tk8-nullvar-1989.pdf}{Author copy}.

\bibitem{Lelong}
P.~Lelong, \emph{Fonctions enti\`eres (\(n\) variables) et fonctions
plurisousharmoniques d'ordre fini dans \(\C^n\)}, J.~Analyse Math.
\textbf{12} (1964), 365--407.
\doi{10.1007/BF02807441}.

\bibitem{Levin}
B.~Ya.~Levin, \emph{Distribution of Zeros of Entire Functions},
revised ed., Translations of Mathematical Monographs, vol.~5,
American Mathematical Society, Providence, RI, 1980.
\doi{10.1090/mmono/005}.

\bibitem{Matheron}
G.~Matheron, \emph{Le covariogramme g\'eom\'etrique des compacts
convexes de \(\R^2\)}, Technical Report N-2/86/G, Centre de
G\'eostatistique, \'Ecole Nationale Sup\'erieure des Mines de Paris, 1986.

\bibitem{Schneider}
R.~Schneider, \emph{Convex Bodies: The Brunn--Minkowski Theory},
2nd expanded ed., Encyclopedia Math. Appl., vol.~151,
Cambridge University Press, Cambridge, 2014.
\doi{10.1017/CBO9781139003858}.

\bibitem{Stoll}
W.~Stoll, \emph{Holomorphic Functions of Finite Order in Several
Complex Variables}, CBMS Regional Conf. Ser. in Math., vol.~21,
American Mathematical Society, Providence, RI, 1974.
\doi{10.1090/cbms/021}.

\end{thebibliography}
\end{document}